\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A counterexample to the Bukh–Conlon conjecture},
  pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory},
  pdfkeywords={balanced rooted trees, extremal numbers, rooted powers, Bukh-Conlon conjecture}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\DeclareMathOperator{\ex}{ex}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\fracp}[1]{\{#1\}}
\title{\bfseries A counterexample to the\\ Bukh--Conlon conjecture}
\author{\href{https://orcid.org/0009-0001-4667-150X}{Bernardo Quintero}}
\date{27 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Bukh and Conlon conjectured an upper bound on the extremal number of
a graph formed from copies of a balanced tree that agree on an
independent set of roots and are otherwise disjoint.
We disprove the conjecture. In our first example the roots are exactly
the leaves, and only the centre lacks a root neighbour.
For each centre and each root in a large fixed set,
there must be a common neighbour. We construct dense graphs in which that requirement
sharply restricts the possible centres. Counterexamples exist at every
rational density at least two, and many can be made strictly balanced.
At density two the conjectured exponent is $3/2$. We show that the
supremum of the possible lower exponents is $8/5$ and that no fixed
tree and power attain it.
\end{abstract}

\section{The cost of sharing roots}\label{sec:intro}

If several copies of a tree agree on their leaves, how hard is it to
keep them disjoint everywhere else? For the tree in Figure~\ref{fig:tree},
the answer depends on a vertex that touches none of the leaves.

All graphs are finite and simple. Write $\ex(n,F)$ for the maximum
number of edges in an $n$-vertex graph containing no copy of $F$.
Copies need not be induced. In a tree $T$ choose a nonempty independent
set $R$ of \emph{roots} and let $I=V(T)\setminus R$ be its nonempty
\emph{interior}. The \emph{power} $T_R^k$ consists of $k$ copies of $T$
with corresponding roots identified and all interiors disjoint.
The tree and the positive integer $k$ are fixed as $n$ grows.

The \emph{density} is $\rho=e(T)/|I|$. The rooted tree is
\emph{balanced} if every subset $U$ of its interior meets at least
$\rho|U|$ edges. Each edge with an endpoint in $U$ is counted once.
Bukh and Conlon~\cite[Conjecture~3.1]{BC} proposed that every balanced
rooted tree satisfies
\begin{equation}\label{eq:bc}
       \ex(n,T_R^k)=O_{T,k}(n^{2-1/\rho}).
\end{equation}
Here and below $T$ in a subscript includes the choice of $R$.

\begin{theorem}\label{thm:short}
Let $S_c$ have a centre $y$ with neighbours $u_1,u_2,v_1,\ldots,v_c$.
Attach two new leaves to each $u_i$ and one to each $v_j$. Take all
these leaves as roots. For $c=4\cdot 2^{512}$ the rooted tree is
balanced of density two and every fixed $k\ge 3c$ satisfies
\[
               \ex(n,(S_c)_R^k)=\Omega_{c,k}(n^{98/65}).
\]
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  inner/.style={circle,fill=black,inner sep=0pt,minimum size=4.8pt},
  root/.style={circle,fill=white,draw=black,line width=.75pt,inner sep=0pt,minimum size=6.2pt},
  every path/.style={line width=.58pt}]
\node[inner,label=above:$y$] (y) at (0,1.18) {};
\foreach \id/\x/\lab/\side/\shiftx in {
    a/-4.5/u_1/east/-2.6pt,b/-2.2/u_2/east/-2.6pt,
    c/.15/v_1/west/2.6pt,d/1.62/v_2/west/2.6pt,e/4.65/v_c/west/2.6pt}{
  \node[inner] (\id) at (\x,0) {};
  \draw (y) -- (\id);
  \node[anchor=\side,xshift=\shiftx,inner sep=2.8pt] at (\x,-.04) {$\lab$};
}
\node at (3.25,0) {$\cdots$};
\foreach \id/\x in {a/-4.5,b/-2.2}{
  \foreach \z in {-.57,.57}{
    \draw (\id) -- (\x+\z,-1.02) node[root] {};
  }
}
\foreach \id in {c,d,e}{
  \draw (\id) -- ++(0,-1.02) node[root] {};
}
\end{tikzpicture}
\caption{The rooted tree $S_c$. Open circles are shared by the copies.
Every copy of $y$ needs a common neighbour with each of the $c$ roots
on the right.}\label{fig:tree}
\end{figure}

The exponent exceeds $3/2$ by $1/130$. The large constant $c$
lets us give a short proof with explicit estimates. Here is the
point of using two kinds of branches. Given the images of the roots
and the centres, each copy of $u_i$ has three prescribed neighbours.
The copies of $v_j$ have just two. We never count the placements of
the latter vertices. Their existence already forces every centre and
every root on the right of the figure to have a common neighbour.
In our random graphs this condition on two large sets costs enough
to change the exponent.

\subsection{Two related extremal problems}

Bukh and Conlon~\cite[Definitions~1.1--1.4 and Lemmas~1.1--1.2]{BC}
studied the family of unions of $k$ distinct labelled copies agreeing
on $R$, allowing further identifications. They obtained matching upper
and lower bounds of order $n^{2-1/\rho}$ for this family when $T$ is
balanced and $k$ is sufficiently large. The lower bound passes to
the single graph $T_R^k$. Theorem~\ref{thm:short} shows why one cannot
pass the upper bound to that graph in general.

The conjecture also appears in
Conlon et al.~\cite[Conjecture~4.1]{CJJ}
and Liu and Dai~\cite[Conjecture~1.2]{LD}.
The rational exponents conjecture asks for \emph{some} graph
realising each prescribed rational exponent between one and two.
Conlon et al.~\cite[Theorem~1.2]{CJJ} give a proof, which they
credit to Epoch AI. That theorem is independent of~\eqref{eq:bc}.

Liu and Dai~\cite[Theorem~1.3 and Remark~6.4]{LD} proved~\eqref{eq:bc}
when every interior vertex has at least two root neighbours.
One root neighbour at each interior vertex suffices~\cite[Theorem~1]{N}.
Theorem~\ref{thm:short} shows that even one exception can change the
answer. It need not do so. For a path rooted at its ends the
bound follows from the theta graph theorem of Faudree and
Simonovits~\cite{FS}. Closer to our example, give each of the $t$
neighbours of a centre exactly $s$ root leaves. For $s\ge2$ and
$t\ge s^3-1$ this tree satisfies~\eqref{eq:bc} by Jiang, Jiang and
Ma~\cite[Theorem~8 and Proposition~9 in the preprint]{JJM}.

The power in Theorem~\ref{thm:short} is also $2$-degenerate.
Delete first the copies of the $v_j$, then the centres, then the
copies of the $u_i$ and finally the roots. Each vertex has at most
two neighbours left when it is deleted. Thus we also obtain a
counterexample to the Erd\H{o}s--Simonovits degeneracy conjecture,
already disproved by other constructions~\cite[Section~1]{L}.

\subsection{How far can the exponent move?}

Write $f(s)=2-1/s$. The first generalisation of
Theorem~\ref{thm:short} concerns the densities at which the
conjecture fails.

\begin{theorem}\label{thm:all}
For every rational $\rho\ge2$ there is a balanced tree of density
$\rho$, rooted precisely at its leaves, and a real $\gamma>f(\rho)$
such that
\[
            \ex(n,T_R^k)=\Omega_{T,k}(n^\gamma)
\]
for every sufficiently large fixed $k$.
\end{theorem}

A stronger balance condition might seem to rule out the examples.
Call a rooted tree \emph{strictly balanced} if every nonempty proper
subset $J$ of the interior meets more than $\rho|J|$ edges.
At integer density this forces a single interior vertex, so
\eqref{eq:bc} follows from the K\H{o}v\'ari--S\'os--Tur\'an
theorem~\cite{KST}. Away from the integers the failures are widespread.

\begin{theorem}\label{thm:strict}
Let $r\ge2$ be an integer and $r<U<r+1$. There is an integer
$d\ge2$ such that for every rational $\rho\in(r,U]$ of reduced
denominator at least $d$, some strictly
balanced tree of density $\rho$, rooted precisely at its leaves,
satisfies
\[
       \ex(n,T_R^k)=\Omega_{T,k}(n^{f(\rho)+1/d})
                  \qquad\text{for every fixed } k\ge d.
\]
\end{theorem}

Within $(r,r+1)$ the possible exceptions can accumulate only at
$r+1$. The tree may depend on $\rho$. The gain in the exponent
and the threshold on the power are uniform on the indicated fractions.

For a rational density $\rho\ge2$, let $E(\rho)$ be the supremum of all real
$\gamma$ for which there exist a balanced rooted tree of that density
and a positive integer $k$ satisfying
$\ex(n,T_R^k)=\Omega(n^\gamma)$. Roots may be any independent set.
The next theorem determines this supremum on part of each interval
$[r,r+1)$.

\begin{theorem}\label{thm:sup}
Let $\rho\ge2$ be rational and put $r=\floor{\rho}$. If $\rho=r$
or $2r(r+1)/(2r+1)\le \rho<r+1$, then
\[
           E(\rho)=f\left(\rho+\frac{r+1-\rho}{r}\right).
\]
The supremum is the same for trees rooted precisely at their leaves.
No fixed tree and power attain it.
\end{theorem}

For example, $E(2)=8/5$, and $E(\rho)=2-2/(\rho+3)$ for all rational
$\rho$ in $[12/5,3)$. We give additional ranges in
Section~\ref{sec:exact}. The upper estimate behind the formula holds at
\emph{every} rational density at least two. It gives a strict saving
for each fixed tree, even if the roots disconnect its interior.

Write $E_{\rm str}$ for the same supremum restricted to strictly
balanced trees. At each integer the two suprema behave differently.

\begin{theorem}\label{thm:jump}
For every integer $r\ge2$,
\[
 E_{\rm str}(r)=f(r)
   < \lim_{\rho\downarrow r} E_{\rm str}(\rho)
   = \lim_{\rho\downarrow r} E(\rho)
   = f(r+1/r).
\]
Both limits are through rational densities. All equalities hold also
when the roots must be exactly the leaves.
\end{theorem}

Thus the strict supremum takes the value $3/2$ at two but approaches
$8/5$ immediately to its right. The construction uses a fixed finite
core throughout a right neighbourhood, for each prescribed accuracy.

The upper estimates in Theorems~\ref{thm:sup} and~\ref{thm:jump}
and Corollary~\ref{cor:bands} use the maximum-density bound
of~\cite[Theorem~2]{N}. Its proof is included in the formal supplement.
The counterexamples in Theorems~\ref{thm:short}--\ref{thm:strict}
and Corollary~\ref{cor:strictseq} are independent of that bound.

Section~\ref{sec:explicit} gives a self-contained proof of
Theorem~\ref{thm:short}. Section~\ref{sec:balance} develops the rules
for building balanced trees. Sections~\ref{sec:incidence}
and~\ref{sec:core} give the random construction and apply it at every
rational density at least two. Section~\ref{sec:exact} determines the
supremum in several ranges by matching a general upper bound with
a recursive choice of tree. Section~\ref{sec:strict} proves the strict results.
It first constructs trees at densities just above an integer and then
extends individual examples to nearby densities. Section~\ref{sec:end}
discusses the limits of the method. We close with a guide to the
formal proofs.

\section{A counterexample of density two}\label{sec:explicit}

We prove Theorem~\ref{thm:short}. Set $Q=2^{512}$, $c=4Q$ and $k=3c$.
Excluding this power excludes every larger one. The tree $S_c$ has
$c+3$ interior vertices and $2c+6$ edges. For an interior set $J$,
let $e_J$ count the edges inside $J$ and from $J$ to the roots.
By taking complements in the interior, balance at density two is
equivalent to $e_J\le2|J|$ for all $J$.
If $y\notin J$, each member of $J$ contributes at most two such
edges. If $y\in J$, each $v_j$ in $J$ contributes two, and each
$u_i$ in $J$ contributes three. The two units allowed for $y$
cover the possible excess.

\subsection{Two properties of the alphabet}

Use the binary incidence relation of~\cite[Section~3]{L}.
Its alphabet $\mathcal A=\F_2^{511}\times\F_2$ has size $Q$.
Two letters $(x,a)$ and $(z,b)$ are incident if
\[
                           a+b=x\cdot z .
\]
The relation is symmetric and each letter is incident with half the
alphabet. Two further properties explain the choice of this relation.

First, complementary letters $(x,a)$ and $(x,a+1)$ have no common
incident letter. Second, let $e$ count the unordered pairs of positions carrying the
same letter in a triple, so $e\in\{0,1,3\}$. A uniform letter is incident with all three
with probability at most $2^{-3+e}$. To see this, discard the case
of complementary letters and keep one copy of each distinct letter.
The remaining $j\ge3-e$ vectors $(x,1)$ are linearly independent.
Indeed, a dependence over $\F_2$ must use an even number of vectors,
hence exactly two, forcing a repetition. The resulting $j$ linear
equations in $(z,b)$ hold with probability $2^{-j}$.

\subsection{The host graph}

For an integer $t\ge1$ put $L=64t$ and $N=2^{130t}$. In each of two
disjoint classes of $N$ vertices give every vertex an independent
uniform word in $\mathcal A^L$. Join vertices in opposite classes
when their letters are incident in every coordinate. Two vertices
remain distinct even if they get the same word. The expected edge
count is $N^2 2^{-L}$.

Call a class good if each pair of distinct vertices agrees in at most
$t$ coordinates. A bad pair agrees on some choice of $t$ coordinates,
so the probability that a given class is bad is at most
\begin{equation}\label{eq:bad}
                        N^2 2^L Q^{-t}=2^{-188t}.
\end{equation}
Expose a good class. A fresh word in the other class meets any three
specified distinct vertices with probability at most
\begin{equation}\label{eq:triple}
                        2^{-3L+3t}=2^{-189t}.
\end{equation}
Indeed, in the triple estimate the sum of $e$ over all coordinates
is the sum of the three pairwise agreement counts.

\subsection{Counting without the intermediate vertices}

All centres in a copy of the power lie in the same class, since they
are at distance two from a common root. All the roots lie in that
class too. Fix the class and prescribe distinct vertices for the
$k$ centres and the $c+4$ roots. We first estimate the cost of the
$c$ roots attached through the vertices $v_j$.

In any one coordinate let $F$ be the set of letters on these $c$
roots. No centre can have the complement of a letter in $F$, since
that centre and the corresponding root need a common neighbour.
For any fixed set $F\subseteq\mathcal A$ of relative size $x$, the
probability that the $c$ letters lie in $F$ and the $k$ centre letters
avoid its complements is
\[
               x^c(1-x)^k=(x(1-x)^3)^c\le(27/256)^c\le 2^{-3c}.
\]
Here $x(1-x)^3$ is largest at $1/4$. There are $2^Q$ choices for $F$
in each coordinate. Thus the probability of this necessary condition,
under the unrestricted law of the class, is at most
\begin{equation}\label{eq:short}
                              2^{(Q-3c)L}.
\end{equation}

Now prescribe distinct vertices of the other class for the $2k$
copies of $u_1,u_2$. Expose the first class. If it is good, each
of the $2k$ fresh words must meet a prescribed triple, and the
words are conditionally independent. By~\eqref{eq:triple} their
joint probability of success is at most $2^{-378tk}$. Multiply
this bound by the indicators of goodness and of the condition
in~\eqref{eq:short}. Dropping the first indicator and averaging
allows us to use~\eqref{eq:short} without any conditioning.

Summing over the prescribed vertices, we find that the probability
of a copy with centres in a good first class is at most
\[
           N^{c+4+3k}2^{(Q-3c)L}2^{-378tk}
                      =2^{t(520-10c)} .
\]
We have paid for $c+4$ roots, $k$ centres and $2k$ further vertices.
There is no factor for the $ck$ copies of $v_j$. If a class is too
small for the prescribed vertices, the event is empty.

By symmetry and~\eqref{eq:bad}, the probability of any copy is at most
\[
                 2(2^{-188t}+2^{t(520-10c)})<2^{-64t-1}.
\]
Even discarding all $N^2$ possible edges whenever a copy occurs
costs less than half the expected edge count. Some graph on $2N$
vertices therefore avoids the power and has at least
$N^2 2^{-64t-1}=N^{98/65}/2$ edges. Consecutive orders have ratio
$2^{130}$. Adding isolated vertices to the preceding graph covers
all sufficiently large orders, since the forbidden graph has no
isolated vertex. This proves Theorem~\ref{thm:short}.\hfill$\square$

\section{Building a tree of prescribed density}\label{sec:balance}

We shall vary both the number of roots at a vertex and the shape of the
interior. We need a way to check balance without testing every subset
after each change. All trees we construct have the leaves as their
root set, so the interior induces a tree. In this section $\rho$ denotes
a target density.

\subsection{Weights on the two sides of a cut}

Give an interior vertex $v$ with $b_v$ root neighbours weight
\[
                w_v=1+b_v-\rho,\qquad w(J)=\sum_{v\in J}w_v.
\]
For a nonempty connected set $J$ of interior vertices,
\begin{equation}\label{eq:w}
                  e_J=\rho|J|+w(J)-1.
\end{equation}
Thus the tree has density $\rho$ precisely when $w(I)=1$.

\begin{lemma}\label{lem:cut}
Suppose the roots are exactly the leaves and $w(I)=1$.
The tree is balanced if and only if deleting
any interior edge leaves two sides of nonnegative weight. It is strictly
balanced if and only if both sides always have positive weight.
\end{lemma}

\begin{proof}
Taking complements in $I$, balance is equivalent to $e_J\le\rho|J|$
for every $J\subseteq I$, with strict inequality for nonempty proper
$J$ in the strict case. For connected $J$ this asks that $w(J)\le1$.
Applying the last inequality to each side of a cut proves necessity
since the two weights sum to one.

Conversely, for a nonempty connected $J$, each component of
$I\setminus J$ is one side of such a cut. Their weights are
nonnegative, so $w(J)\le1$, strictly if $J$ is proper and all cut
weights are positive. For disconnected $J$ add the inequalities for
$e_J$ over its components.
\end{proof}

The cut test gives a first way to make the example strict while keeping
just one interior vertex without a root neighbour.

\begin{corollary}\label{cor:strictseq}
For the same $c$ and $k$ as in Theorem~\ref{thm:short} and every
integer $d\ge32$, there is a strictly balanced tree of density
\[
                  \rho=2+\frac{c}{cd+3}
\]
whose $k$th power has extremal number $\Omega_{c,d,k}(n^{98/65})$.
\end{corollary}

\begin{proof}
Extend each $v_j$ away from $y$ to a path of $d$ interior vertices,
including $v_j$ itself. Retain the old root at $v_j$. Give each
new interior vertex one root leaf and the far end a second one.
There are $cd+3$ interior vertices and $c(d+1)+4$ roots, giving
the stated density. Put $\delta=\rho-2$. Each side of an interior
cut away from $y$ has weight $1-i\delta$ for some $1\le i\le d$.
Indeed, this side is a suffix of one path or a single $u_i$.
Since $0<d\delta<1$, Lemma~\ref{lem:cut} gives strict balance.

The new power contains the old one. Every graph used for the lower
bound in Theorem~\ref{thm:short} therefore works here as well, and
$\rho<2+1/d\le65/32$ gives $f(\rho)<98/65$.
\end{proof}

\subsection{Paths with a specified weight}\label{sec:paths}

For the rest of the section take a rational $\rho\ge2$ with reduced
denominator $b$, and write $r=\floor{\rho}$. An interior path to be
attached to an interior vertex is read from its free tip towards the
attachment. Let $P_i=\fracp{-i\rho}$, where braces denote fractional
part. At its $i$th vertex attach
\begin{equation}\label{eq:path}
                     \rho-1+P_i-P_{i-1}
\end{equation}
root leaves.
This number is $\ceil{i\rho}-\ceil{(i-1)\rho}-1$, hence
either $r-1$ or $r$. The first $i$ vertices have total weight $P_i$.
The values $P_1,\ldots,P_b$ run through the multiples of $1/b$ in
$[0,1)$. Stopping at the right place supplies any such weight.
At length $b$ the path has weight zero. Attaching it at any interior
vertex preserves the total weight and all old cut weights.
The new neighbour of the attachment vertex has a root of its own.
This gives a new root at distance two from the attachment vertex.

\subsection{Making both orientations available}\label{sec:connector}

Our next random host will have different alphabets on its two sides.
We shall be able to exclude an embedding in one prescribed orientation.
The following construction of Liu and Dai~\cite[Section~6, (6.3)]{LD},
read from the other end of their path, turns this into an ordinary
extremal lower bound.

Take two copies of a balanced tree of density $\rho$ rooted at its leaves.
Choose an interior vertex with a root neighbour. Join its two copies by
a path with $2b$ new interior vertices. Reading from the left endpoint,
give the new vertices root leaves as in~\eqref{eq:path}, now starting
with $P_0=1$ and using the old $P_i$ for $i\ge1$. This reduces only
the first count by one, leaving all counts nonnegative. The new
vertices have total weight $P_{2b}-P_0=-1$. The combined tree has
weight one. A cut along the connector after $i$ new vertices leaves
weight $P_i$ on the left, for $0\le i\le2b$. For an old cut the
weight on the side away from the connector has not changed.
Lemma~\ref{lem:cut} applies, and the roots are still precisely the leaves.

The connector has odd length. In any embedding of the power in a
bipartite graph, the chosen vertices of the two halves lie in opposite
classes. In each half the copies of the chosen vertex share a root
neighbour, so they all lie in the same class. Thus both orientations
of the original power occur.

\section{Charging one edge for distance two}\label{sec:incidence}

For the general construction we want the following effect.
Once a vertex has enough prescribed roots at distance two, the
restriction on its possible images should be almost as costly as
a further edge in each copy. We must also control the cost of
ordinary edges at vertices of any fixed degree. We use separate
alphabets for these two purposes.

Let $[q]=\{1,\ldots,q\}$, where $q\ge4$, and fix a positive integer
$D$. The first alphabet consists of \emph{rows} $x\in A=[q]^D$.
A letter of the second alphabet is a \emph{query} $(i,z)\in[D]\times[q]$.
It meets $x$ exactly when $x_i=z$. Each letter meets a fraction $1/q$
of the opposite alphabet. Two rows have a common query exactly when
they agree in some position.

\subsection{The restriction on two lists of rows}

The following estimate is weaker than the vertex-isoperimetric
inequality of Brakensiek~\cite[Theorem~1.1]{Br} for tensor powers
of cliques. We give the slicing argument of~\cite[Lemma~2.7]{Br}
in the form needed here.

\begin{lemma}\label{lem:iso}
If $F\subseteq A$ has uniform measure $x$, then the set of rows that
agree somewhere with every member of $F$ has measure at most
$1-x^{1/q}$.
\end{lemma}

\begin{proof}
We prove that the set of rows disagreeing everywhere with at least
one member of $F$ has measure at least $x^{1/q}$. In dimension zero
the assertion holds for both subsets of the one-point space.

Slice $F$ by its first position, and let $u\ge v$ be the two largest
slice measures in dimension $D-1$, counting ties. For $q-1$ choices
of the first symbol of the new row we can use the heaviest slice.
For the remaining symbol we use the second heaviest. Induction gives
the lower bound
\[
                 (1-1/q)u^{1/q}+v^{1/q}/q.
\]
In the $q$th power of this expression every monomial apart from
the pure $u$ term is at least $v$ before multiplication by its
coefficient. The coefficient of $u$ is
$\alpha=(1-1/q)^q\ge1/q$, since $(1+1/(q-1))^{q-1}<e<3$ and $q\ge4$.
The power is therefore at least
\[
                  \alpha u+(1-\alpha)v
                   \ge \frac{u+(q-1)v}{q}\ge x .
                  \qedhere
\]
\end{proof}

Consider two independent lists of independent uniform rows, of lengths
$c$ and $k=Kc$, where $K$ is a positive integer. We ask that every
row in the first list have a common query with every row in the
second. The position of agreement is free to vary with the pair.
Sum over the possible sets $F$ of rows present in the first list.
Lemma~\ref{lem:iso} bounds the probability by
\begin{equation}\label{eq:lists}
          2^{|A|}\max_{0\le x\le1}x^c(1-x^{1/q})^k
                   \le 2^{|A|}(K/q)^k .
\end{equation}
Indeed, putting $z=x^{1/q}$, the maximum of $z^{qc}(1-z)^k$ occurs
at $z=q/(q+K)$, where $1-z\le K/q$. We can choose $c\ge|A|$
\emph{after} fixing both alphabets. The cost of summing over $F$
then leaves an upper bound of $(2K/q)^k$.

\subsection{Uniform control of common neighbours}

For a rational $s>1$ choose $q$ to be a sufficiently large perfect
power that makes $q^s$ an integer. In the two classes of a bipartite
graph take $N=q^{sL}$ vertices each. Their labels are independent
uniform words of length $L$, over rows in the first class and over
queries in the second. We require incidence at every coordinate,
so the expected number of edges is $N^2 q^{-L}$.

For the ordinary edge count we will expose the entire first class.
A rare list of rows with a large common neighbourhood could then
invalidate the estimate for a prescribed star. The extra dimension
$D$ lets us exclude all such lists at once.

\begin{lemma}\label{lem:mom}
Fix $H\ge1$ and $0<\eta<1$. For $q$ sufficiently large as above and
then $D$ sufficiently large, the following holds outside an event of
probability $o(q^{-L})$ on the first class as $L\to\infty$.
For every $1\le h\le H$ and any $h$ distinct vertices in that class,
a fresh query word meets all $h$ with conditional probability at most
$q^{-(h-\eta)L}$.
\end{lemma}

\begin{proof}
Assume $q^\eta\ge2$. Choose a positive integer $J$ so that
$2^{1-J}q^{sH+1}<1$, and take $D\ge J^2q^{HJ}$.
Fix $h$ distinct vertices. In a single word coordinate let $P$ be
the fraction of queries meeting all $h$ of their rows.

To estimate $\E P^J$, ask $J$ independent queries in this coordinate.
Two of them ask for the same position with probability at most
$J^2/D$. Otherwise each of the $h$ independent rows must satisfy
$J$ conditions on different positions. Averaging gives
\[
                    \E P^J\le q^{-hJ}+J^2/D\le 2q^{-hJ}.
\]
The probability for a whole word is a product of $L$ independent
copies of $P$. By Markov's inequality applied to its $J$th power,
the chance that this product exceeds $2^Lq^{-hL}$ is at most
$2^{(1-J)L}$. A union bound over at most $HN^H$ lists gives an
exceptional probability of $o(q^{-L})$ by the choice of $J$.
\end{proof}

\section{Counterexamples at every rational density from two on}
\label{sec:core}

We now specify the part of a tree that we shall count. Start with
a tree on two nonempty parts $X,Y$, with every edge between the parts.
Give each $y\in Y$ a positive number $b_y$ of private root leaves.
Call this rooted tree the \emph{core}. Write
\[
            u=|X|,\qquad v=|Y|,\qquad
            p=\sum_{y\in Y}b_y,\qquad e=u+v-1+p.
\]
Here $p$ counts its roots and $e$ its edges.
For each $x\in X$, add $c$ more roots at distance two, each reached
through a distinct new interior vertex. All new vertices and roots
are private to their respective paths. Write $F_c$ for this enlarged
tree, with root set $R_c$. We shall use $F_c$ inside a larger tree,
so we do not require $F_c$ itself to be balanced.

\begin{lemma}\label{lem:core}
Fix the core. For any real
\[
                       1<s<\frac{e+u}{u+v}
\]
there exist fixed positive integers $c,k$ and bipartite graphs on
$2N$ vertices with $\Omega(N^{f(s)})$ edges that contain no copy of
$(F_c)_{R_c}^k$ placing the copies of $X$ in the first class.
The orders can be taken to form a geometric progression tending
to infinity.
\end{lemma}

\begin{proof}
Increasing $s$ slightly within the interval, we may take $s$ rational.
Choose $\eta\in(0,1)$ so that
\[
                    \Delta=e+u-(s+\eta)(u+v)>0 .
\]
The gain $u$ comes from~\eqref{eq:lists}, once for each $x\in X$.
We have to pay for the $cu$ new roots. They are shared across
the copies, so taking $k$ large relative to $c$ keeps this cost small.

Let $H$ be the maximum degree in the core at a vertex of $Y$. Choose a
positive integer $K$ so large that $s(p+u)/K<\Delta/2$. Now choose
$q$ with $q^\eta\ge2K$ and $D$ as in Lemma~\ref{lem:mom}, with
$q^s$ integral. Take $c\ge |A|$ and $k=Kc$, increasing $c$ if
necessary so that $k\Delta/2>1$. All these choices precede the
choice of $L$.

Use the random graph of Section~\ref{sec:incidence}. Prescribe distinct
first-class indices for the $p+cu$ roots and the $ku$ copies of $X$,
and distinct second-class indices for the $kv$ copies of $Y$. Leave
all the new intermediate vertices unassigned. For each $x$, its $c$
new roots and its $k$ copies must satisfy the condition in~\eqref{eq:lists}
in every coordinate. The index sets for different $x$ are disjoint.
By independence across coordinates, the probability of all these
requirements is at most
\[
                   (2K/q)^{kuL}\le q^{-(1-\eta)kuL}.
\]

Expose the first class. Outside the exceptional event of
Lemma~\ref{lem:mom} the conditional probability that the prescribed
vertices meet all the core edges is at most
$q^{-(e-\eta v)kL}$. Indeed, each of the $kv$ query words is fresh,
and the degrees at $Y$ sum to $e$ per copy. As in
Section~\ref{sec:explicit}, multiply this uniform bound by the
indicator of the first-class conditions, drop the indicator of
goodness and average. Summing over assignments gives at most
\[
  N^{p+cu+k(u+v)} q^{-(e+u-\eta(u+v))kL}
                          \le q^{-kL\Delta/2}.
\]
This is $o(q^{-L})$, and so is the probability of an exceptional
first class. Discarding all edges when a forbidden copy occurs thus
loses $o(N^2q^{-L})$ in expectation. The claim follows from
$N^2q^{-L}=N^{f(s)}$.
\end{proof}

\subsection{From a core to an ordinary extremal bound}

Suppose a core has been extended to a balanced tree of rational
density $\rho\ge2$, rooted at its leaves, with $X\cup Y$ in its
interior and all core roots still roots. To realise the extra paths in $F_c$, attach $c$
paths of weight zero at each $x\in X$ as in Section~\ref{sec:paths}.
On each path use the first new neighbour of $x$ and any one of its
root leaves. Thus $F_c$ sits inside the extension, with its root and
interior vertices still of the same kind. Every power of $F_c$ embeds
in the corresponding power of the extension.

Take the two halves and the connector of Section~\ref{sec:connector}
at a vertex of $Y$. In an ordinary embedding of this last power,
one half would give the orientation excluded by Lemma~\ref{lem:core}.
Padding the hosts with isolated vertices as before and increasing the
power if desired, we conclude that every
\begin{equation}\label{eq:price}
                  1<s<\frac{e+u}{u+v}
\end{equation}
gives a balanced tree of density $\rho$ with a lower bound of order
$n^{f(s)}$ for all sufficiently large fixed powers.

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Write $r=\floor{\rho}$, $a=r+1-\rho$ and $m=\floor{\rho/a}$.
Use a single vertex in $X$ and give it $m$ neighbours in $Y$.
Every vertex of $Y$ carries $r$ private roots and has weight $a$.
The core has weight $1-\delta$, where
\[
                         \delta=\rho-ma\in[0,a).
\]
If $\delta>0$, attach one path of weight $\delta$ at the centre.
This is possible by Section~\ref{sec:paths}, since $\delta$ lies
on the same rational grid as $\rho$. Every cut away from the centre
has weight in $[0,1]$, so Lemma~\ref{lem:cut} gives balance.

Here $u=1$, $v=m$ and $e=(r+1)m$. Hence the right side of
\eqref{eq:price} is
\begin{equation}\label{eq:star}
        \frac{(r+1)m+1}{m+1}
             =\rho+\frac{1-\delta}{m+1}>\rho .
\end{equation}
Choose $s$ strictly between $\rho$ and this number and take
$\gamma=f(s)$.
\end{proof}

\section{The sharp supremum}\label{sec:exact}

We first bound the gain that \emph{any} tree can achieve. Throughout
this section, $\rho\ge2$ is rational, $r=\floor{\rho}$, and
$a=r+1-\rho$.

\subsection{Adding a root where one is missing}

Let $(T,R)$ be balanced of density $\rho$, now allowing arbitrary
independent roots. For each interior vertex without a root neighbour
attach one new leaf and make it a root. Call the resulting tree $T'$
and its root set $R'$. Every power of $T$ embeds in the corresponding
power of $T'$. While $T'$ may lose balance, the one-neighbour
theorem in its maximum-density form~\cite[Theorem~2]{N} gives
\begin{equation}\label{eq:one}
   \ex(n,T_R^k)\le\ex(n,(T')_{R'}^k)
       = O_{T,k}(n^{f(\lambda_*)}),\qquad
   \lambda_*=\max_{\varnothing\ne J\subseteq I}\frac{e'_J}{|J|},
\end{equation}
where $e'_J$ counts the edges inside $J$ and from $J$ to $R'$.
The maximum includes the full interior, so $\lambda_*\ge\rho$.
Every old root remains independent of all the new ones.

Take any nonempty $J\subseteq I$, let $j=|J|$ and let $z$ be the
number of new roots attached at vertices of $J$. There are two useful
bounds on $e'_J$. First, balance gives $e_J\le\rho j$. Second, its
singleton case gives at most $r$ old root neighbours per vertex, and
the forest on $J$ has at most $j-1$ edges. Thus
\[
               e'_J\le\rho j+z,\qquad
               e'_J\le j-1+r(j-z)+z.
\]
The first bound increases with $z$ and the second decreases.
Taking weights $(r-1)/r$ and $1/r$ eliminates $z$ and gives
\begin{equation}\label{eq:upper}
            \lambda_*\le \rho+\frac{a}{r}-\frac{1}{r|I|}.
\end{equation}
By~\eqref{eq:one} this proves $E(\rho)\le f(\rho+a/r)$ with a strict
saving in the exponent for every fixed tree.

\subsection{A branch that can be repeated}

To approach the upper bound, we want a large core in which the
proportion of vertices of $X$ is close to $a/r$. Recall that these
vertices have weight $1-\rho$, and those in $Y$ have weight $a$.
If the total weight is zero, the proportion is exactly right.

Call a bipartite interior tree with parts $X,Y$ a \emph{branch} if it has a
specified top vertex and the subtree consisting of any vertex and all
its descendants has weight in $[0,1]$. This includes the full tree.
The weights are those of the core, with $r$ roots at each $y\in Y$
and none at $X$.

\begin{lemma}\label{lem:repeat}
If there is a branch of weight zero with top in $X$, then
$E(\rho)=f(\rho+a/r)$, even when the roots must be exactly the leaves.
\end{lemma}

\begin{proof}
Let the branch have $u$ vertices of $X$ and $v$ of $Y$. Then
$av=(\rho-1)u$, so $u/(u+v)=a/r$. Attach $t$ disjoint copies at
their tops to one new vertex in $Y$, giving it $r$ root leaves.
The resulting core has $M=t(u+v)+1$ interior vertices, weight $a$
and $e=\rho M+a-1$ edges by~\eqref{eq:w}.

If $a<1$, attach a path of weight $1-a$ to the new vertex. The
weight on either side of every interior edge now lies in $[0,1]$.
Thus the core has a balanced extension. All interior vertices have
degree at least two, since a terminal vertex of a branch cannot be
in $X$ with its negative weight. The bound in~\eqref{eq:price} for
this core tends to
\[
           \frac{e+tu}{M}=\rho+\frac{tu+a-1}{M}
                       \ \longrightarrow\ \rho+\frac{a}{r}.
\]
For any $s$ strictly between $1$ and the limit, first fix $t$ large
enough, then choose the tree and power as in Section~\ref{sec:core}.
This proves the lower bound. The upper bound is~\eqref{eq:upper}.
\end{proof}

For integer $\rho=r$ a branch of weight zero consists simply of a
top in $X$ with $r-1$ children in $Y$. More generally, this works
with $(\rho-1)/a$ children whenever that number is an integer.
We now give a recursion that applies even when this ratio is not
an integer.

\subsection{An integer descent}

Write $a=h/b$ in lowest terms. Measure weights in units of $1/b$.
A vertex of $Y$ contributes $h$ units, and a vertex of $X$ contributes
$-B$ units, where $B=rb-h$. Write
\[
                     B=jh+H,\qquad 0\le H<h .
\]
A top in $X$ with $j$ children in $Y$ misses the target by $H$ units.
We shall make up this deficit with smaller branches below those
children.

\begin{lemma}\label{lem:seed}
A branch of weight zero with top in $X$ exists if $H=0$ or if
\[
                       j\ge r,\qquad h-H\le b-h .
\]
\end{lemma}

\begin{proof}
We have treated $H=0$. Suppose $H>0$ and put $K=b-h$.
An $X$ vertex with $j+1$ children in $Y$ gives a branch of weight
$h-H$, a positive integer at most $K$ in the present units.

Suppose we have a branch with top in $X$ of weight $s$ with
$1\le s\le K$. Each $Y$ vertex can take $m=\floor{K/s}$ copies
as children without exceeding $b$. We claim that $j$ such vertices
can take enough copies to supply at least $H$ units in total.
Indeed, $ms>K/2$, since $m\ge1$ and $K<(m+1)s$. Also
\[
             rK=(j+1-r)h+H>2H
\]
because $j\ge r$ and $h>H$. Hence $jms>H$.

Distribute $\ceil{H/s}\le jm$ copies among $j$ vertices of $Y$,
at most $m$ copies at each. Give these $j$ vertices a common new
parent in $X$. Its branch has weight
\[
                  jh+s\ceil{H/s}-B=s\ceil{H/s}-H\in[0,s).
\]
All other descendant weights lie in $[0,b]$. Iteration reaches zero
by integer descent.
\end{proof}

For instance, at $\rho=12/5$ the two contributions are $-7$ and
$3$ in fifths, so $j=2$ and $H=1$. Start with three children of a
single $X$ vertex, giving weight $2$. In each of the next two steps,
give just one of the two new $Y$ vertices a copy of the preceding
branch. The successive weights are $1$ and $0$. The final branch
has three vertices of $X$ and seven of $Y$.

\begin{proof}[Proof of Theorem~\ref{thm:sup}]
Lemma~\ref{lem:repeat} gives the integer case. Suppose now that
$\rho\ge2r(r+1)/(2r+1)$, or equivalently $a\le(r+1)/(2r+1)$.
We may assume $H>0$. We have
\[
              j=\floor{r/a-1}\ge 2r-2\ge r,
     \qquad h-H\le b-h\ \Longleftrightarrow\ (j+3)a\le r+1 .
\]
When $j=2r-2$ the assumption on $a$ is exactly what is needed.
For $j\ge2r-1$ use $a\le r/(j+1)\le(r+1)/(j+3)$.
Lemmas~\ref{lem:seed} and~\ref{lem:repeat} give equality.
Nonattainment follows from~\eqref{eq:one} and~\eqref{eq:upper}.
\end{proof}

\begin{corollary}\label{cor:bands}
The conclusion of Theorem~\ref{thm:sup} also holds at
$\rho=r+1/(r+1)$ and on each interval
\[
       \frac{(r+1)(i+2)}{i+3}\le\rho\le r+1-\frac{r}{i+2}
                    \qquad (r\le i\le 2r-3,\ i\text{ integral}).
\]
\end{corollary}

\begin{proof}
At the individual density, $(\rho-1)/a=r$. For an interval the
assumption reads $r/(i+2)\le a\le(r+1)/(i+3)$. Equality on the
left gives $H=0$. Otherwise $j=i$, since $(r+1)/(i+3)<r/(i+1)$.
Now $(j+3)a\le r+1$, so the same descent applies.
\end{proof}

\section{Strict balance away from the integers}\label{sec:strict}

At integer density $r$ the situation is rigid. If $|I|>1$,
strict balance gives $e_{\{v\}}<r$ at every interior vertex $v$.
The total number of root edges is then at most $(r-1)|I|$.
There are at most $|I|-1$ other edges, contradicting $e(T)=r|I|$.
Since the roots form a nonempty independent set and the tree is
connected, the single interior vertex is adjacent to every root.
Its power is $K_{r,k}$. For $r\ge2$ the star is itself strictly
balanced, with exactly its leaves as roots. The upper bound
\eqref{eq:bc} follows from K\H{o}v\'ari, S\'os and Tur\'an~\cite{KST}
or from~\cite[Theorem~1]{N}. The norm graphs
of Alon, R\'onyai and Szab\'o~\cite[Corollary~6]{ARS} give the
matching lower bound for $k>(r-1)!$. Thus $E_{\rm str}(r)=f(r)$.

\subsection{Just above an integer}

\begin{proof}[Proof of Theorem~\ref{thm:jump}]
For $r<\rho<r+1$, inequality~\eqref{eq:upper} gives
$E_{\rm str}(\rho)\le E(\rho)\le f(\rho+(r+1-\rho)/r)$.
The last expression tends to $f(r+1/r)$ as $\rho$ decreases to $r$.
It remains to attain every smaller exponent uniformly near $r$.

Fix $r<s<r+1/r$. Take one central vertex in $Y$, join it to
$u\ge2$ vertices of $X$, and give each of these $r-1$ further
neighbours in $Y$. Give the outer vertices of $Y$ the usual $r$
roots each, but give the central vertex only $r-1$. The core has
$M=1+ur$ interior vertices and $e=rM-1$ edges. Thus
\[
                 \frac{e+u}{M}=r+\frac{u-1}{1+ur}.
\]
Choose $u$ large enough to make this greater than $s$.
Lemma~\ref{lem:core} fixes $c$ and $k_0$ for this choice, independently
of the density $\rho$ that will now be prescribed.

Write $\rho=r+\theta$ with $\theta$ rational and
$0<\theta<1/(2uc(r+1))$. We must attach $c$ paths at every $X$
vertex. A path of weight zero would violate strict balance. Instead
give every path the same small positive weight $z=(r+1)\theta$.
Reading the tree towards its centre, each outer vertex of $Y$ has
weight $1-\theta$, so the branch ending at a vertex of $X$ has weight
\[
          x=1-\rho+(r-1)(1-\theta)+cz=cz-r\theta.
\]
The centre contributes $-\theta$. This is why we removed one root
there. The entire half has weight $y=ux-\theta$. We have
$0<\theta\le x\le y<ucz<1/2$ and $0<z<1$.

Join two such halves by an edge between their centres. At one centre
attach a final path of weight $1-2y$. Both prescribed path weights
are multiples of $1/b$, where $b$ is the reduced denominator of
$\rho$. Section~\ref{sec:paths} realises them by paths shorter
than $b$, so all their nonempty initial segments have weights
strictly between zero and one. The total weight is one and each
interior edge separates two sides of strictly positive weight.
Lemma~\ref{lem:cut} gives strict balance.

Every centre has a root neighbour, so all its copies lie on the same
side in a bipartite embedding. The two centres lie on opposite sides.
One half would therefore realise the orientation forbidden by
Lemma~\ref{lem:core}. As in Section~\ref{sec:core}, we obtain the
lower bound $\Omega(n^{f(s)})$ for every fixed $k\ge k_0$, throughout
the stated range of $\theta$. Letting $s$ increase to $r+1/r$ proves
the two limits.
\end{proof}

\newpage
\subsection{Extending a tree to nearby densities}

Further from $r$ we make the inequalities strict by a small change
in how the edges contribute to the density. The crucial
point is that we can do this while retaining every old root and
every old interior vertex, and hence retaining the obstruction
to embedding the power.

\begin{lemma}\label{lem:round}
Let $T$ be a balanced tree of density $\rho\ge2$, rooted precisely
at its leaves, with $M$ interior vertices. Let $\sigma=p/b$ be in
lowest terms, $b\ge2$. If
\begin{equation}\label{eq:round}
             \frac{M+1}{b}<\sigma-\rho<1-\frac{M+1}{b},
\end{equation}
then $T$ extends to a strictly balanced tree of density $\sigma$,
rooted precisely at its leaves, keeping all old roots and interior
vertices of their original kinds.
\end{lemma}

\begin{proof}
Split one unit from each edge between its interior endpoints. A
root edge pays its full unit to its unique interior endpoint. For
an interior edge $vw$, pay $v$ the weight of the component on the
$w$ side of that edge, and conversely. By Lemma~\ref{lem:cut} this
is a nonnegative split of one unit. Every $v$ receives
\[
                    b_v+1-w_v=\rho,
\]
since the components beyond its interior neighbours partition
$I\setminus\{v\}$.

Replace each interior split by two positive multiples of $1/b$
summing to one, changing each share by at most $1/b$. This is possible
even for an original split of zero and one. Since each interior degree is at most $M-1$, the total at
any vertex changes by at most $(M-1)/b$. By~\eqref{eq:round}, the additional
amount needed there to reach $\sigma$ is a multiple of $1/b$ strictly
between zero and one.

For an amount $t$ of this kind attach a path as in
Section~\ref{sec:paths}, using $\sigma$ in place of $\rho$.
Choose its length $n$ with $1\le n<b$ so that
$P_n=\fracp{-n\sigma}=t$. Each of the new interior vertices $i$
sends $P_i$ along the edge towards the old tree, keeping $1-P_i$.
It also receives $P_{i-1}$ from the preceding vertex when $i>1$.
Together with~\eqref{eq:path} this gives exactly $\sigma$ at vertex
$i$. All the $P_i$ for $1\le i\le n$ are strictly between zero
and one by coprimality.

Every interior vertex now receives $\sigma$, so summing gives the
required density. Every nonempty proper set of interior vertices has
an interior edge leaving it. This edge pays a positive amount outside
the set. Hence the number of edges meeting the set strictly exceeds
its total receipts. The new vertices have root neighbours and every
old leaf remains a leaf.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strict}]
Fix a real $x\in(r,r+1)$. We first find a single balanced tree
whose density is below $x$ but whose lower exponent exceeds $f(x)$.
Put
\[
            a=r+1-x,\qquad m=\ceil{x/a}-1 .
\]
Then $m\ge r$ and $0<x-ma\le a<1$. Rearranging gives
\[
           r\le \rho:=\frac{(r+1)m}{m+1}<x
                   <\frac{(r+1)m+1}{m+1}.
\]
At density $\rho$ the star construction in~\eqref{eq:star} uses
exactly $m$ neighbours, since $\rho/(r+1-\rho)=m$.
The right endpoint of the last display is the threshold in that
construction. Choose $s$ between $x$ and this endpoint. We obtain one
balanced tree $T$ of density $\rho$ and a number $k_0$ such that a
lower bound of order $n^{f(s)}$ holds for every fixed $k\ge k_0$.

For $\sigma$ sufficiently close to $x$, the difference $\sigma-\rho$
stays bounded away from zero and one. The gain $f(s)-f(\sigma)$
stays bounded away from zero as well. The tree $T$ is
fixed, so Lemma~\ref{lem:round} applies to all rational $\sigma$ in
this neighbourhood with sufficiently large reduced denominator.
Each new power contains the corresponding old power, preserving
the lower bound. We can therefore choose a single integer $d_x\ge k_0$
as a denominator threshold and guarantee a gap greater than $1/d_x$
throughout the neighbourhood.

It remains to cover densities arbitrarily close to $r$. In the
proof of Theorem~\ref{thm:jump} fix $r<s<r+1/r$ and then choose
$\varepsilon>0$ small enough that the construction works for all
rational $\sigma\in(r,r+\varepsilon)$ and $r+\varepsilon<s$.
The gain there is at least $f(s)-f(r+\varepsilon)>0$ and the
power threshold is uniform. Cover the remaining compact interval
$[r+\varepsilon,U]$, if nonempty, by finitely many of the preceding
neighbourhoods. A common $d$ follows by increasing all thresholds to
their maximum, at least two, and taking $1/d$ smaller than the gain
near $r$.
\end{proof}

\section{Further questions}\label{sec:end}

Does~\eqref{eq:bc} hold for every balanced rooted tree of density
less than two? In that range an interior vertex can have at most
one root neighbour, by the singleton bound on $e_J$. Both of our
constructions use vertices with at least two.

The method of Section~\ref{sec:exact} leaves gaps at some rational
densities above two. For instance, the estimates here give
\[
                        f(13/5)\le E(9/4)\le f(21/8).
\]
The upper estimate follows from~\eqref{eq:upper}. For the lower
estimate take a central $Y$ vertex and attach $t$ copies of the
following arm. Starting at the centre, add a path $X,Y,X$ and
give its last vertex two further neighbours in $Y$. Every $Y$
vertex has two roots. Reading back towards the centre, the final
$X$ vertex with its two children has weight $1/4$, and including its parent raises the
weight to one. The first $X$ vertex then brings the sum to $-1/4$.
At this vertex attach a path of weight $1/4$ outside the core.
The arm now has weight zero. A final path of weight $1/4$ at the
centre gives balance. The core has $5t+1$ interior vertices,
$u=2t$ of them in $X$, and $11t+2$ edges.
The correcting paths lie outside the core. We therefore use
\eqref{eq:price} with $(e+u)/(5t+1)=(13t+2)/(5t+1)\to13/5$.

The supremum concerns many trees. Even for the particular tree and
power in Theorem~\ref{thm:short} we do not determine the exact growth
rate. Here~\eqref{eq:one} gives $\lambda_*=7/3$. The set
$\{y,u_1,u_2\}$ attains the maximum. Without $y$ the ratio is at
most two, and with $y$ each $v_j$ adds just two edges. This gives
an upper exponent of $11/7$ against the lower exponent $98/65$.

Finally, Theorem~\ref{thm:strict} leaves open whether every
noninteger rational density above two admits a strictly balanced
counterexample.

\section*{Formal verification}

The accompanying Lean~4 formalisation proves
Theorems~\ref{thm:short}--\ref{thm:jump}, including nonattainment.
The definition of a copy is an injective graph homomorphism.
The vertices of a power are the disjoint union of the roots and
$k$ indexed copies of the interior. In the supremum theorem the
tree and $k$ are chosen before the lower bound for all sufficiently
large orders. Both choices of the allowed root sets are checked.

The \href{https://github.com/king-tero/bukh-conlon-counterexample}{\texttt{king-tero/bukh-conlon-counterexample}} repository on GitHub
uses Lean~4.34.1 with a pinned version of Mathlib. The axiom checks
allow only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Negation of~\eqref{eq:bc} in general & \verb|BC.not_bukh_conlon|\\
Theorem~\ref{thm:short} & \verb|BC.counterexample|\\
Corollary~\ref{cor:strictseq} & \verb|BC.strict_counterexample|, \verb|BC.Larger.density|\\
Theorem~\ref{thm:all} & \verb|Density.rational_counterexample|\\
Theorem~\ref{thm:strict} & \verb|Endpoint.uniform_strict_half_open|\\
Theorem~\ref{thm:sup}, integers & \verb|Density.integer_supremum|\\
Theorem~\ref{thm:sup}, intervals & \verb|Bands.band_supremum|\\
Corollary~\ref{cor:bands} & \verb|Density.sharp_ceiling|, \verb|Bands.j_band_supremum|\\
Theorem~\ref{thm:jump} & \verb|Endpoint.strict_jump|, \verb|Endpoint.right_limit|\\
\bottomrule
\end{tabular}
\end{center}

The supplement includes the formal proofs of the one-neighbour
bounds~\cite[Theorems~1 and~2]{N} and the norm graph estimate used
at integer densities. In Corollary~\ref{cor:bands} the single density
uses the specialisation $(\rho-1)/(r+1-\rho)=r$.
The text gives some intermediate statements in greater generality.
In particular, the formal proof uses specific cores and paths to
obtain Theorem~\ref{thm:all}. The two calculations in Section~\ref{sec:end}
are handwritten applications of the method.

\section*{Acknowledgement}
AI assisted with the research, literature searches, exposition and
formal verification.

\end{document}